\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The number of nonequivalent order-preserving squares in a word}, pdfauthor={Dylan Ireland}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem*{hypothesis}{Hypothesis}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\file}[1]{\texttt{#1}}
\title[Nonequivalent order-preserving squares in a word]{The number of nonequivalent order-preserving squares in a word}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
Two words of the same length over ordered alphabets are order-isomorphic if their letters compare in the same way at all
pairs of places. An order-preserving square is a word $uv$ with $u$ and $v$ order-isomorphic, and two such squares are
equivalent if they are order-isomorphic as whole words. Let $Q(n,s)$ be the largest number of pairwise nonequivalent
order-preserving squares that occur in one word of length $n$ over $s$ letters. Kociumaka, Radoszewski, Rytter and
Wale\'n stated the hypothesis (2016) that $Q(n,s)=\Theta(n)$ with constants that do not depend on $s$. We show that this
is false: for all $n\ge s\ge2$ we have $sn/256<Q(n,s)<sn$. That $Q(n,s)=O(sn)$ was known from work of Gawrychowski,
Ghazawi and Landau (2023), and we give a short proof with the constant $1$. The words for the lower bound are explicit.
We interleave two increasing sequences, raise a single letter, and repeat every letter equally often. For $q\ge1$ the
interleaved word has length $16q-1$ and contains $8q$ nonequivalent order-preserving squares. After one letter is raised
there are $4q^2+7q$.
\end{abstract}

\maketitle

\section{Introduction}

A \emph{word} is a finite sequence of letters from a linearly ordered alphabet, and a \emph{factor} of a word is a block
of consecutive letters. Two words $u$ and $v$ of the same length are \emph{order-isomorphic}, written $u\approx v$, if
for all $i$ and $j$ the $i$th letter of $u$ is smaller than the $j$th letter of $u$ exactly when the $i$th letter of $v$
is smaller than the $j$th letter of $v$. In other words, some strictly increasing map takes the letters of $u$ to those
of $v$. Then we also say that $u$ and $v$ have the same \emph{order type}. An \emph{order-preserving square} is a word
$uv$ with $u$ and $v$ nonempty and $u\approx v$. In this paper we just say \emph{square}. Two squares are
\emph{equivalent} if they are order-isomorphic as whole words, and a \emph{class} is an equivalence class of squares. For
example, $132\,254$ and $132\,132$ are squares whose halves are all order-isomorphic, but the two squares are not
equivalent, because the first and the fourth letter are different in the one and equal in the other. Order-preserving
squares, with algorithms that find them, already appear in a paper of 2013 by Crochemore and others \cite{CIKKL}. In a
word without equal letters, the squares with halves of at least two letters are the squares in permutations that
Avgustinovich, Kitaev, Pyatkin and Valyuzhenich \cite{AKPV} studied.

Kociumaka, Radoszewski, Rytter and Wale\'n \cite{KRRW} counted these squares in two ways, as different words and up to
equivalence. Their equivalence is the one above: it is defined for words and applied to the squares themselves, not only
to their halves. (For the parameterized squares of Remark~\ref{rem:param} this is written out in
\cite[Section 2.3]{HTNIBR}.) The difference matters here, because many of the squares that we count below have halves of
the same order type and differ only as whole words. We study the second
number. Let $Q(n,s)$ be the largest number of pairwise nonequivalent squares among the
factors of a word of length $n$ over an alphabet with $s$ letters, that is, the largest number of classes that one such
word can contain. In \cite{KRRW} it is called $\mathrm{SQ}'_{\mathrm{op}}(n,s)$. Not all $s$ letters have to occur, and
appending a letter to a word destroys no factor, so $Q(n,s)$ does not decrease when $n$ or $s$ grows. The word with $n$
equal letters contains squares of the lengths $2,4,\dots,2\lfloor n/2\rfloor$, so $Q(n,s)\ge\lfloor n/2\rfloor$, and by
\cite[Theorem 4.4]{KRRW} we have $Q(n,s)\le\bigl(\binom s2+\frac{11}6\bigr)n$. So for every fixed $s$ the number is linear
in $n$. On the basis of experiments the authors stated a hypothesis with three parts. The second part is this.

\begin{hypothesis}[Kociumaka, Radoszewski, Rytter and Wale\'n {\cite[Hypothesis 7.1]{KRRW}}]
For every $s\ge2$ we have $Q(n,s)=\Theta(n)$, with constant factors that are independent of $s$.
\end{hypothesis}

Gawrychowski, Ghazawi and Landau \cite{GGL} improved the upper bound to $O(sn)$, even for squares that are different as
words. (They call $uv$ a square only if $u\ne v$. The squares $uu$ add at most $n$ different words, by a theorem of
Brlek and Li \cite{BL}.) They also gave words with at least $sn/12$ squares that are different as words
\cite[Section 3]{GGL}. But for $s\ge3$ the squares that they count there have at most $s/2$ different lengths and begin
with at most $n/s$ equal letters, and the order type of such a square depends only on its length and on the number of
equal letters at its beginning. So they form at most $n/2$ classes, and this count does not help to bound $Q(n,s)$ from
below. As a next step the authors propose to bound the number of squares that are not order-isomorphic
\cite[Section 6]{GGL}. An algorithm of Nakashima, Radoszewski and Wale\'n \cite{NRW} finds this number for a given word
of length $n$ in time $O(n\log n)$. As far as we know, no lower bound for $Q(n,s)$ that grows with $s$ has been
published; the corresponding entry in \cite[Table 1]{HTNIBR}, a paper of 2026, is a dash. We show that the upper bound
has the right order.

\begin{theorem}\label{thm:words}
For all integers $q,L\ge1$ there is a word of length $(16q-1)L$ with $12q$ different letters that contains at least
$4q^2L$ pairwise nonequivalent order-preserving squares.
\end{theorem}

\begin{theorem}\label{thm:order}
For all integers $n\ge s\ge2$,
\[
\frac{sn}{256}<Q(n,s)<sn .
\]
The upper bound holds for all $n,s\ge1$. For $s>n\ge2$ we have $Q(n,s)=Q(n,n)$ and $n^2/256<Q(n,s)\le n^2/4$.
\end{theorem}

Clearly $Q(1,s)=0$ and $Q(n,1)=\lfloor n/2\rfloor$. So Theorem~\ref{thm:order} covers all other $n$ and $s$, and for all
$n,s\ge2$ the number $Q(n,s)$ lies between $n\min(n,s)/256$ and $n\min(n,s)$. In particular the hypothesis is false: for
every $C\ge1$ the inequality $Q(n,s)\le Cn$ fails for all $s\ge256C$ and all $n\ge s$.

The lower bound in Theorem~\ref{thm:order} is new, as far as we know. The upper bound improves the constant in the
bound $O(sn)$ of \cite{GGL}. There the proof of Lemma~14 gives at most $64s+3$ squares $uv$ with $u\ne v$ for each place
where they begin. Their bound is stronger in another respect, because it counts squares that are different as words. Our
proof counts every class at its last occurrence, as Fraenkel and Simpson \cite{FS} did for ordinary squares. At most two
different ordinary squares can have their last occurrence at the same place. For classes of order-preserving squares
this is not true \cite[Remark 4.1]{KRRW}, but we show that there are at most $s$. The outline of the proof is the one
that is used for parameterized squares in \cite[Section 3]{HTNIBR}. The order of the letters makes it shorter.

The other two parts of the hypothesis are false as well. The third part is the same statement for parameterized
squares. In \cite{HTNIBR}, Hamai, Taketsugu, Nakashima, Inenaga, Bannai and Radoszewski found words with $\Omega(sn)$
nonequivalent squares of that kind and proved that there are always fewer than $sn$. The first part, on Abelian squares,
is refuted in the repository \cite{wisp}, with a proof in Lean, where it is noted that the other two parts are outside
that result. Our construction is close in spirit to that of \cite{HTNIBR}: there, too, long squares are told apart by
special letters that are far away from each other, and every letter is repeated equally often. The repetition of letters
is also used in \cite{GGL}. A parameterized square need not be order-preserving, so the words of \cite{HTNIBR} do not
answer the question for $Q(n,s)$ directly. In the other direction, our words also contain many nonequivalent
parameterized squares (Remark~\ref{rem:param}).

\section{The words}\label{sec:words}

The idea is as follows. In a word that consists of two interleaved arithmetic progressions with the same difference,
every factor whose length is a multiple of $4$ is a square, but the order type of such a factor depends only on its
length and on the parity of the place where it begins. We choose the progressions so that some letters occur in both of
them, always at the same distance, and this distance is about half the length of the word. Then we raise one of two
equal letters by a little. No half of a square contains both of them, so all these factors are still squares. But a
factor that contains both of them now shows how far they are from its beginning.

We number the places of a word from $0$ and write $w(x)$ for the letter of $w$ at the place $x$. All letters are integers.
Let $q\ge1$ and $N=16q-1$. For $0\le x<N$ let
\[
v(x)=
\begin{cases}
x & \text{if $x$ is even,}\\
x+8q-1 & \text{if $x$ is odd.}
\end{cases}
\]
So $v$ consists of two interleaved increasing sequences of even numbers. Let $a=4q-1$ and $b=12q-2$. Then $a$ is odd,
$b$ is even, $0<a<b<N$, $b-a=8q-1$ and $v(a)=v(b)=12q-2$. The word $w$ is obtained from $v$ by raising one letter
by~$1$:
\[
w(a)=12q-1,\qquad w(x)=v(x)\quad\text{for } x\ne a .
\]
For $q=1$ we have $a=3$ and $b=10$, and the words are
\begin{align*}
v&=0\;\;8\;\;2\;\;10\;\;4\;\;12\;\;6\;\;14\;\;8\;\;16\;\;10\;\;18\;\;12\;\;20\;\;14,\\
w&=0\;\;8\;\;2\;\;11\;\;4\;\;12\;\;6\;\;14\;\;8\;\;16\;\;10\;\;18\;\;12\;\;20\;\;14.
\end{align*}
Figure~\ref{fig:word} shows $w$ for $q=2$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=3.7mm,y=1.3mm]
  \foreach \p in {1,3,5,9,11,13,15} {\draw[black!45] (\p,\p+15) -- (\p+15,\p+15);}
  \draw[densely dashed] (7,22) -- (22,22);
  \foreach \p in {0,2,4,6,8,10,12,14,16,18,20,22,24,26,28,30} {\fill (\p,\p) circle[radius=1.3pt];}
  \foreach \p in {1,3,5,9,11,13,15,17,19,21,23,25,27,29} {\fill (\p,\p+15) circle[radius=1.3pt];}
  \draw[fill=white] (7,22) circle[radius=1.3pt];
  \fill (7,23) circle[radius=1.3pt];
  \node[above left] at (7,23) {$a$};
  \node[below right] at (22,22) {$b$};
  \foreach \p in {3.5,13.5,23.5} {\draw[dotted,thick] (\p,-2) -- (\p,46);}
  \node at (8.5,47) {first half};
  \node at (18.5,47) {second half};
  \draw (-0.5,-3) -- (30.5,-3);
  \foreach \p in {0,5,10,15,20,25,30} {\draw (\p,-3) -- (\p,-4) node[below] {\small $\p$};}
\end{tikzpicture}
\caption{The word $w$ for $q=2$. The point above the place $x$ has height $w(x)$. Lines join equal letters, which are
$15$ places apart. The letter at the place $a=7$ was raised from $22$ to $23$ and is no longer equal to the letter at
$b=22$. The dotted lines bound the halves of a square of length $20$. No half is long enough to contain both ends of a
line, and a square that contains $a$ and $b$ shows where one line is missing.}
\label{fig:word}
\end{figure}

We use three simple facts.
\begin{enumerate}
\item[(i)] $v(x+2)=v(x)+2$ for $0\le x<N-2$.
\item[(ii)] The letter $12q-2$ occurs in $v$ only at the places $a$ and $b$, because $v$ is strictly increasing on the
even places and strictly increasing on the odd places.
\item[(iii)] For $0\le x<N-1$ we have $w(x)<w(x+1)$ if $x$ is even, and $w(x)>w(x+1)$ if $x$ is odd. The same holds for
$v$. For $v$ the differences are $v(x+1)-v(x)=8q$ in the first case and $v(x)-v(x+1)=8q-2$ in the second, and raising a
letter at an odd place makes none of them smaller.
\end{enumerate}

The letters at the even places of $v$ are $0,2,\dots,16q-2$, and those at the odd places are $8q,8q+2,\dots,24q-4$.
Together these are the $12q-1$ even numbers from $0$ to $24q-4$. The word $w$ has one more letter, namely $12q-1$, since
$12q-2$ still occurs at the place $b$. So $w$ has $12q$ different letters.

For $L\ge1$ let $V$ and $W$ be the words of length $NL$ that we get from $v$ and $w$ by writing every letter $L$ times:
\[
V(y)=v(\lfloor y/L\rfloor),\qquad W(y)=w(\lfloor y/L\rfloor)\qquad(0\le y<NL).
\]
The places $xL,xL+1,\dots,xL+L-1$ form the \emph{run} $x$. The word $W$ is the word of Theorem~\ref{thm:words}.

\section{Proof of Theorem~\ref{thm:words}}\label{sec:proof}

\begin{lemma}\label{lem:same}
A factor of $W$ that does not meet both the run $a$ and the run $b$ is order-isomorphic to the factor of $V$ at the same
places.
\end{lemma}

\begin{proof}
The two factors can differ only in the run $a$. If they do not meet it, they are equal. If they meet it, then they do
not meet the run $b$, so by (ii) all their letters outside the run $a$ are even numbers different from $12q-2$. Such a
number is either smaller than both $12q-2$ and $12q-1$ or larger than both. So no comparison changes when the letter
$12q-2$ in the run $a$ is replaced by $12q-1$.
\end{proof}

\begin{lemma}\label{lem:square}
If $1\le k\le4q-1$, then every factor of $W$ of length $4kL$ is an order-preserving square.
\end{lemma}

\begin{proof}
Each half consists of $2kL$ consecutive places. The numbers of the runs that contain its first and its last place differ
by at most $2k\le8q-2$. Since $b-a=8q-1$, no half meets both the run $a$ and the run $b$. By Lemma~\ref{lem:same} both
halves are order-isomorphic to the factors of $V$ at the same places. For every place $y$ of the first half, (i) gives
\[
V(y+2kL)=v(\lfloor y/L\rfloor+2k)=V(y)+2k .
\]
Adding the same number to all letters changes no comparison. So the halves are order-isomorphic.
\end{proof}

Let $P$ be the set of all pairs $(x,k)$ of integers with
\[
1\le k\le4q-1,\qquad 0\le x\le a,\qquad x+4k-1\ge b,\qquad x+4k\le N-1 .
\]
For $(x,k)\in P$ and $0\le t<L$ let $F(x,k,t)$ be the factor of $W$ of length $4kL$ that begins at the place $xL+t$.
There is such a factor, because $xL+t+4kL\le(N-1)L+t<NL$.

\begin{lemma}\label{lem:different}
The words $F(x,k,t)$ with $(x,k)\in P$ and $0\le t<L$ are pairwise nonequivalent order-preserving squares.
\end{lemma}

\begin{proof}
They are squares by Lemma~\ref{lem:square}. Suppose that $F=F(x,k,t)$ and $F'=F(x',k',t')$ are order-isomorphic. Their
lengths are equal, so $k=k'$.

By (iii) the letters of neighboring runs are different. So $F$ begins with exactly $L-t$ equal letters, namely those in
the run $x$, and $F'$ begins with exactly $L-t'$ equal letters. Hence $t=t'$.

The letters of $F$ at its places $0,L,2L,\dots,(4k-1)L$ are $w(x),w(x+1),\dots,w(x+4k-1)$. In the same way we find
$w(x'),w(x'+1),\dots,w(x'+4k-1)$ in $F'$. Therefore
\begin{equation}\label{eq:compare}
w(x+i)<w(x+j)\iff w(x'+i)<w(x'+j)\qquad(0\le i,j<4k).
\end{equation}
For $i=0$ and $j=1$ this and (iii) show that $x$ and $x'$ have the same parity. Now let $i=a-x$ and $j=b-x$. By the
definition of $P$ we have $0\le i<j<4k$, and
\[
w(x+i)=w(a)=12q-1>12q-2=w(b)=w(x+j).
\]
Let $c=x'+i$, so that $x'+j=c+8q-1$. By \eqref{eq:compare} we have $w(c)>w(c+8q-1)$. The place $c$ has the same parity as
$x+i=a$, so $c$ is odd and $c+8q-1$ is even. If $c\ne a$, then
\[
w(c)=v(c)=c+8q-1=v(c+8q-1)=w(c+8q-1),
\]
which is a contradiction. So $c=a$, and $x'=a-i=x$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:words}]
The word $W$ has length $(16q-1)L$ and $12q$ different letters. By Lemma~\ref{lem:different} it remains to show that $P$
has $4q^2$ elements. For given $k$ the conditions on $x$ are
\[
\max(0,\,12q-1-4k)\le x\le\min(4q-1,\,16q-2-4k).
\]
If $k\le2q-1$, then $12q-1-4k\ge4q+3$, and there is no such $x$. If $k=2q+i$ with $0\le i<q$, then $x$ runs from
$4q-1-4i$ to $4q-1$, which gives $4i+1$ values. If $k=4q-1-i$ with $0\le i<q$, then $x$ runs from $0$ to $4i+2$, which
gives $4i+3$ values. These are all $k$ from $2q$ to $4q-1$. So the number of elements of $P$ is
\[
\sum_{i=0}^{q-1}(4i+1)+\sum_{i=0}^{q-1}(4i+3)=1+3+5+\dots+(4q-1)=(2q)^2 .\qedhere
\]
\end{proof}

\section{Proof of the lower bound in Theorem~\ref{thm:order}}\label{sec:lower}

Let $n\ge s\ge2$. If $s\le15$, the word with $n$ equal letters gives $Q(n,s)\ge\lfloor n/2\rfloor\ge n/3>sn/256$.

Now let $s\ge16$. Put $q=\lfloor s/16\rfloor$ and $L=\lfloor n/(16q)\rfloor$. Both are at least $1$, because $16q\le
s\le n$. The word $W$ for these numbers has length $(16q-1)L\le n$ and $12q\le s$ different letters. We append copies of
its last letter until the length is $n$. By Theorem~\ref{thm:words} this word contains at least $4q^2L$ nonequivalent
squares. Since $\lfloor z\rfloor>z/2$ for every real number $z\ge1$, we have $q>s/32$ and $L>n/(32q)$. Therefore
\[
4q^2L>4q^2\cdot\frac{n}{32q}=\frac{qn}{8}>\frac{sn}{256}.
\]

Let $s>n\ge2$. A word of length $n$ has at most $n$ different letters, and only their order matters. So $Q(n,s)=Q(n,n)$,
and the lower bound is the one for $s=n$. A nonempty factor of even length in a word of length $n$ is given by its first
place and its length, and there are $\lfloor n/2\rfloor\cdot\lceil n/2\rceil\le n^2/4$ possibilities.

\section{Proof of the upper bound in Theorem~\ref{thm:order}}\label{sec:upper}

We say that a word $A$ of length $p$ \emph{has period} $m$ if $A(y)=A(y+m)$ for $0\le y<p-m$. If two factors of a word
have period $m$ and have at least $m$ consecutive places in common, then the factor that they form together has period
$m$ as well, because any two places at distance $m$ in it lie in one of the two factors. Order-isomorphic words have
equal letters at the same pairs of places, so if one of them has period $m$, then so has the other.

\begin{lemma}\label{lem:period}
Let $s\ge2$ and $m\ge1$, and let $A$ be a word of length $p>sm$ over $s$ letters. If $A$ without its last $m$ letters is
order-isomorphic to $A$ without its first $m$ letters, then $A$ has period $m$.
\end{lemma}

\begin{proof}
The assumption is that
\begin{equation}\label{eq:shift}
A(e)<A(f)\iff A(e+m)<A(f+m)\qquad(0\le e,f<p-m).
\end{equation}
Then the same is true with $=$ in place of $<$. For $0\le c<m$ consider the sequence $A(c),A(c+m),A(c+2m),\dots$ of the
letters at the places $c+jm<p$. By \eqref{eq:shift}, applied to the places $e$ and $e+m$ in both orders, all pairs of
neighbors in it compare in the same way. So the sequence is constant, strictly increasing or strictly decreasing. The
sequence for $c=0$ has more than $s$ terms, because $sm<p$. There are only $s$ letters, so it is constant, say
$A(jm)=\lambda$ for all $j$.

Suppose that the sequence for some $c$ is not constant. Then its terms are different from each other. It has at least
$s$ terms, because $c+(s-1)m<sm<p$. So it has exactly $s$ terms, and each of the $s$ letters is one of them. Hence
$A(c+jm)=\lambda=A(jm)$ for exactly one $j$ with $0\le j<s$. But by \eqref{eq:shift}, with $=$ in place of $<$, the
equation $A(jm)=A(c+jm)$ holds for all these $j$ or for none. Since $s\ge2$, this is a contradiction. So all these
sequences are constant.
\end{proof}

\begin{lemma}\label{lem:last}
Let $s\ge2$, and let $P_1,\dots,P_r$ be prefixes of a word $z$ over $s$ letters that are order-preserving squares, with
lengths $2p_1<\dots<2p_r$. If $r>s$, then $P_1$ is order-isomorphic to a factor of $z$ that begins at a place greater
than $0$.
\end{lemma}

\begin{proof}
We use the following fact several times. A factor that lies in the first half of $P_j$ is order-isomorphic to the factor
$p_j$ places further right, which lies in the second half. We call that factor its copy.

If $2p_1\le p_r$, then $P_1$ lies in the first half of $P_r$ and has a copy that begins at the place $p_r$. So let
$p_r<2p_1$. Let $m$ be the smallest of the differences $p_{j+1}-p_j$ with $1\le j<r$. There are $r-1\ge s\ge2$
differences, and their sum is $p_r-p_1<p_1$. Hence $sm<p_1$. Every single difference is less than $p_1-m$, because there
is another one, which is at least $m$.

First we show that the prefix $X$ of $z$ of length $p_1$ has period $m$. Choose $i$ with $p_{i+1}-p_i=m$, and let $A$ be
the first half of $P_i$. It lies in the first halves of $P_i$ and of $P_{i+1}$. So it has two copies, which begin at the
places $p_i$ and $p_i+m$. The last $p_i-m$ letters of the first copy are the first $p_i-m$ letters of the second copy.
Hence $A$ without its first $m$ letters is order-isomorphic to $A$ without its last $m$ letters. Since $p_i\ge p_1>sm$,
Lemma~\ref{lem:period} shows that $A$ has period $m$, and so has its prefix $X$.

For $1\le j\le r$ the factor $X$ lies in the first half of $P_j$. So the factors of length $p_1$ that begin at the
places $p_1,\dots,p_r$ are copies of $X$ and have period $m$. The ones that begin at $p_j$ and $p_{j+1}$ have
$p_1-(p_{j+1}-p_j)>m$ places in common. Therefore the factor $Z$ of $z$ from the place $p_1$ to the place $p_r+p_1-1$
has period $m$.

Let $g$ be the smaller one of $p_2-p_1$ and $p_r-p_2$. Since $r\ge3$, we have $g\ge m$. The prefix of $z$ of length
$p_1+g$ lies in the first half of $P_2$, because $p_1+g\le p_2$. Its copy begins at the place $p_2$ and ends at the
place $p_2+p_1+g-1\le p_r+p_1-1$. So the copy lies in $Z$ and has period $m$, and the prefix has period $m$ as well. It
has the $g$ places from $p_1$ to $p_1+g-1$ in common with $Z$. Therefore the prefix of $z$ of length $p_r+p_1$ has
period $m$.

Finally $m+2p_1\le p_r+p_1$. So the factor of length $2p_1$ that begins at the place $m$ lies in this prefix, and by
periodicity it is equal to $P_1$.
\end{proof}

\begin{proof}[Proof of the upper bound]
For $s=1$ we have $Q(n,1)=\lfloor n/2\rfloor<n$. Let $s\ge2$, and take a word of length $n$ over $s$ letters. For every
class of squares in it we mark the place where the last square of this class begins. Two classes that are marked at the
same place $y$ have squares of different lengths there. If more than $s$ classes were marked at $y$, then
Lemma~\ref{lem:last}, applied to the suffix that begins at $y$, would show that the shortest of these squares is
order-isomorphic to a factor that begins later. This factor would be a square of the same class, a contradiction. So at
most $s$ classes are marked at each place. No square begins at the last place. So there are at most $s(n-1)$ classes.
\end{proof}

\section{Remarks}\label{sec:remarks}

\begin{remark}[The effect of the one raised letter]\label{rem:exact}
For $L=1$ the numbers can be found exactly: $v$ contains $8q$ classes of squares, and $w$ contains $4q^2+7q$. Indeed, by
(iii) a square of length greater than $2$ in $v$ or $w$ has halves of even length, since otherwise the first two letters
would increase in one half and decrease in the other. So its length is $4k$ with $1\le k\le4q-1$, and all factors of
these lengths are squares by Lemma~\ref{lem:square} and its proof. Factors of length $2$ give two classes. In $v$ the
order type of a factor of length $4k$ is determined by the parity of its first place, by (i). Both parities occur, and
by (iii) they give different types. This gives $2+2(4q-1)=8q$ classes. In $w$ the same holds, by Lemma~\ref{lem:same},
for the factors that do not contain both $a$ and $b$. Such a factor lies in the first $12q-2$ places or in the last
$12q-1$ places. So $k\le3q-1$, and for these $k$ both parities occur, which gives $2(3q-1)$ classes. For a factor of
length $4k$ that contains both $a$ and $b$, the proof of Lemma~\ref{lem:different} shows that no other factor of $w$ is
order-isomorphic to it. These factors are given by the $4q^2$ pairs in $P$ and by the $q$ pairs with $x+4k=N$ and $3q\le
k\le4q-1$, which were left out of $P$ to have room for $t>0$. The sum is $2+2(3q-1)+4q^2+q=4q^2+7q$.
\end{remark}

\begin{remark}[Parameterized squares]\label{rem:param}
Two words are equivalent in the parameterized sense if a one-to-one renaming of the letters takes one to the other. A
\emph{parameterized square} is a word $uv$ whose halves are equivalent in this sense, and two of them are equivalent if
they are so as whole words. Order-isomorphic words are equivalent in the parameterized sense, so all $F(x,k,t)$ are
parameterized squares. Those with $k\ge2q+1$ are pairwise nonequivalent in the parameterized sense as well. To see this,
let $F(x,k,t)$ and $F(x',k,t')$ be equivalent. As before we get $t=t'$. Let $I$ be the set of all $i$ with $0\le
i\le4k-8q$ and $w(x+i)=w(x+i+8q-1)$. These are the letters of $F(x,k,t)$ at the places $iL$ and $(i+8q-1)L$, so $I$ is
the same for $x'$. For even $c$ the letters $w(c)=c$ and $w(c+8q-1)\ge c+16q-2$ are different, and for odd $c$ the
letters $w(c)$ and $w(c+8q-1)$ are equal except for $c=a$. So $I$ consists of all $i$ in this range for which $x+i$ is
odd, except $i=a-x$. The range has at least five elements, so $I$ is not empty, and its elements show the parity of $x$.
The missing element then shows $a-x$. Hence $x=x'$. Only one pair in $P$ has $k=2q$. So $W$ contains at least
$(4q^2-1)L$ nonequivalent parameterized squares, and the words $W$ give another proof that the number of these squares
can have order $sn$ \cite[Theorem 2]{HTNIBR}.
\end{remark}

\begin{remark}[Small lengths]\label{rem:small}
Short words do not show the growth in Theorem~\ref{thm:order}. A computer search through all words of length $n\le8$ gives
$Q(n,n)=n-1$ for these $n$. The word $7\;\,8\;\,2\;\,3\;\,6\;\,1\;\,3\;\,5\;\,0\;\,4$ of length $10$ contains $10$
classes. The first of the words $w$ of Section~\ref{sec:words} that contains more classes than it has places is the one
for $q=3$, with length $47$ and $57$ classes. This may be the reason why experiments suggested a linear bound.
\end{remark}

\section{Computations}\label{sec:computations}

The programs are in the directory \file{anc} that comes with this paper. They are written in Python, need no other
packages, and each of them runs for less than a minute. The theorems, the lemmas and Remarks~\ref{rem:exact}
and~\ref{rem:param} do not depend on them. Only Remark~\ref{rem:small} rests on a computation.

\begin{itemize}
\item \file{verify.py} works straight from the definitions. It builds $W$ for $18$ pairs $(q,L)$ with $q\le8$ and
$L\le6$, finds the squares $F(x,k,t)$ and compares them with each other. For $14$ of these pairs, among them the eight
with $L=1$, it also counts all classes. It confirms Remark~\ref{rem:exact} for $q\le8$ and
the number in Remark~\ref{rem:param}, and it repeats the arithmetic in Section~\ref{sec:lower} for all $2\le s\le
n\le600$. For the upper bound it lists all words over $2$, $3$ and $4$ letters up to the lengths $11$, $8$ and $6$, and
finds no place where more than $s$ classes have their last square. For Remark~\ref{rem:small} it lists all words of
length up to $8$, one for each order type. It also confirms what we say about the word in \cite[Remark 4.1]{KRRW} and,
in seven examples, about the words in \cite[Section 3]{GGL}.
\item \file{second\_check.py} shares no code with it. It counts the classes from the lengths of the longest
order-isomorphic factors that begin at two given places, for $L=1$ and nine values of $q$ up to $24$, for ten pairs
with $L\ge2$, and for all words of length up to $8$. It also carries out the proof of Lemma~\ref{lem:different}: it gets
a square $F(x,k,t)$ with the letters replaced by random numbers in the same order and finds $x$, $k$ and $t$ from it,
for $q\le7$ and $L\le5$. It tests Lemma~\ref{lem:period} on all short words over $2$ and $3$ letters, and the upper
bound on $2000$ random words.
\end{itemize}

The file \file{small\_words.json} has examples for Remark~\ref{rem:small}: a word of every length $n\le12$ with its number
of classes. For $n\le8$ this number is $Q(n,n)$.

\section{Questions}\label{sec:questions}

What is the right constant? For $s=12q$ Theorem~\ref{thm:words} gives $Q(n,s)>sn/48$ for infinitely many $n$, and the
upper bound is $sn$. We did not try to improve either of them.

A related question is how many classes of squares can have their last square at the same place of a word over $s$
letters. By Lemma~\ref{lem:last} there are at most $s$. The word of length $28$ in \cite[Remark 4.1]{KRRW} has three such
classes at its first place. In the word $w$, with $s=12q$ letters, the squares of lengths $8q,8q+4,\dots,12q$ that begin
at the place $a$ contain $b$ as well. By Remark~\ref{rem:exact} none of them is order-isomorphic to another factor. So
there can be at least $s/12+1$.

\subsection*{Acknowledgments}
The examples, the proofs, the programs and the text were made with generative AI tools under the author's direction. The
author takes full responsibility for the contents.


\begin{thebibliography}{9}
\raggedright

\bibitem{AKPV}
S. Avgustinovich, S. Kitaev, A. Pyatkin, and A. Valyuzhenich, On square-free permutations, \emph{J. Autom. Lang. Comb.}
\textbf{16} (2011), no. 1, 3-10. \href{https://doi.org/10.25596/jalc-2011-003}{doi:10.25596/jalc-2011-003}.

\bibitem{BL}
S. Brlek and S. Li, On the number of squares in a finite word, \emph{Comb. Theory} \textbf{5} (2025), no. 1.
\href{https://doi.org/10.5070/C65165014}{doi:10.5070/C65165014}, \href{https://arxiv.org/abs/2204.10204}{arXiv:2204.10204}.

\bibitem{CIKKL}
M. Crochemore, C. S. Iliopoulos, T. Kociumaka, M. Kubica, A. Langiu, S. P. Pissis, J. Radoszewski, W. Rytter, and
T. Wale\'n, Order-preserving suffix trees and their algorithmic applications, preprint, 2013.
\href{https://arxiv.org/abs/1303.6872}{arXiv:1303.6872}.

\bibitem{FS}
A. S. Fraenkel and J. Simpson, How many squares can a string contain?, \emph{J. Combin. Theory Ser. A} \textbf{82} (1998),
112-120. \href{https://doi.org/10.1006/jcta.1997.2843}{doi:10.1006/jcta.1997.2843}.

\bibitem{GGL}
P. Gawrychowski, S. Ghazawi, and G. M. Landau, Order-preserving squares in strings, in: \emph{34th Annual Symposium on
Combinatorial Pattern Matching (CPM 2023)}, LIPIcs \textbf{259}, 2023, 13:1-13:19.
\href{https://doi.org/10.4230/LIPIcs.CPM.2023.13}{doi:10.4230/LIPIcs.CPM.2023.13}.

\bibitem{HTNIBR}
R. Hamai, K. Taketsugu, Y. Nakashima, S. Inenaga, H. Bannai, and J. Radoszewski, Tight bounds on the number of
non-equivalent parameterized squares in a word, preprint, version 2, 2026.
\href{https://arxiv.org/abs/2408.04920}{arXiv:2408.04920}. The upper bound is also in a paper of the first five authors:
On the number of non-equivalent parameterized squares in a string, in: \emph{String Processing and Information Retrieval
(SPIRE 2024)}, Springer, 2024, 174-183.
\href{https://doi.org/10.1007/978-3-031-72200-4_13}{doi:10.1007/978-3-031-72200-4\_13}.

\bibitem{KRRW}
T. Kociumaka, J. Radoszewski, W. Rytter, and T. Wale\'n, Maximum number of distinct and nonequivalent nonstandard
squares in a word, \emph{Theoret. Comput. Sci.} \textbf{648} (2016), 84-95.
\href{https://doi.org/10.1016/j.tcs.2016.08.010}{doi:10.1016/j.tcs.2016.08.010}. We quote the numbers of
\href{https://arxiv.org/abs/1604.02238}{arXiv:1604.02238}.

\bibitem{NRW}
Y. Nakashima, J. Radoszewski, and T. Wale\'n, Fast computation of $k$-runs, parameterized squares, and other generalised
squares, in: \emph{33rd Annual European Symposium on Algorithms (ESA 2025)}, LIPIcs \textbf{351}, 2025, 8:1-8:18.
\href{https://doi.org/10.4230/LIPIcs.ESA.2025.8}{doi:10.4230/LIPIcs.ESA.2025.8}.

\bibitem{wisp}
wispiANt, \emph{Nonequivalent abelian squares in a word}, folder \file{abelian-squares} of the repository
\file{lean-proofs}, commit 2a73303 of 23 December 2026. \url{https://github.com/wispiANt/lean-proofs}.

\end{thebibliography}
\end{document}